\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdftitle={Sharp one-sided detection windows under a critical sparse pole count},pdfauthor={Robert Barritz}]{hyperref}
\input{glyphtounicode}\pdfgentounicode=1
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Var}{Var}
\newcommand{\ellog}{\ell}
\PaperTitle{Sharp one-sided detection windows under a critical sparse pole count}
\PaperAuthors{Robert Barritz}\PaperPublicVersion{1}\PaperEditionDate{3 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Under a global pole count \(N(T)=O(T/\sqrt{\log T})\), the sharp
series-dependent scale for one-sided detection is \(\sqrt{\log\log U}\).
For real absolutely summable exponential expansions with a controlled
remainder, a prescribed width detects every expansion at every sufficiently
late start precisely when its ratio to this scale tends to infinity.
For each fixed multiple and each prescribed sequence of starts, there is
one expansion that remains negative on a subsequence of those windows. The same harmonic sum
that forces these negative windows pays for the positive detection filter.
\end{abstract}
\PaperAssuranceStatus{Both theorems have complete proofs in Lean. An independent build from source verified the critical-count classification in both directions and the finite-filter theorem. Both retain candidate status for circulation and specialist scrutiny. No qualified human mathematical reading is documented.}
\section{The detection window}
Fix \(0<B<2\) and \(\theta<B\). Let \(g\) be real and locally integrable on \([0,\infty)\), with
\begin{equation}\label{exp}
 g(u)=\sum_{\rho\in\mathcal S} a_\rho e^{\rho u}+O(e^{\theta u}),\qquad
 \sum_\rho |a_\rho|<\infty .
\end{equation}
The distinct exponents are finite in bounded height ranges, with
\(0\le\Re\rho\le B=\sup_\rho\Re\rho\). Coefficients are nonzero, respect conjugation
together with the spectrum, and are positive for real \(\rho\). Put
\[
 \ellog(t)=\log(2+t),\quad N(T)=\#\{\rho:0\le\Im\rho\le T\},\quad
 I_\theta(U,w)=\int_U^{U+w} e^{-\theta u}\max(g(u),0)\,du .
\]
The range \(0\le\Re\rho\le B<2\) retains the comparison class of the preceding papers; the construction below uses bounded real shifts and \(B>0\). To the right of \(\theta\) the exponents give actual simple poles of the Laplace transform.
Indeed the series of partial fractions, obtained initially to the right of \(B\), converges
normally on compact sets away from the exponents, and the remainder transform is holomorphic
to the right of \(\theta\).

For \(U>e\) put \(q(U)=\sqrt{\log\log U}\). Logarithms are natural unless marked
otherwise. For the fixed \(B,\theta\), write \(\mathcal C\) for the expansions
above with \(N(T)\ll_g(1+T)/\sqrt{\log(2+T)}\).
\begin{theorem}[Critical-count classification]\label{main}
For every \(g\in\mathcal C\) there exist \(C,d>0\) such that
\begin{equation}\label{result}
 I_\theta(U,Cq(U))\ge e^{dU}\qquad(U\text{ sufficiently large}).
\end{equation}
For any prescribed positive finite width \(H\), every \(g\in\mathcal C\)
satisfies \(I_\theta(U,H(U))\ge e^{dU}\) eventually for some \(d>0\)
if and only if \(H(U)/q(U)\to\infty\). The counting constant, onset,
\(C\) and \(d\) may depend on the fixed expansion and threshold.
\end{theorem}
Given \(D>0\) and any sequence tending to infinity, our obstruction is a
single expansion with zero remainder and unattained \(B\), strictly negative
on \([U,U+Dq(U)]\) along a subsequence. The choice of expansion depends
on the multiple and the starts. No monotonicity of \(H\) is required.

\paragraph{Where the scale comes from.}
An octave at \(X=2^j\) can hold \(n_j\asymp X/\sqrt j\) poles.
Small transform values across a cluster cost order \((n_j/X)^2/h\)
against a logarithmic integral budget \(h\). In the upper bound the
smoothing used to replace background zeros with prescribed targets costs
order \((n_j/X)^2/L\) in support length. Both calculations balance a
harmonic sum against a squared length. Removing the frequencies below the
smoothing cutoff must fit the same budget.

We adapt the separation and assembly arguments of \cite[\S\S2--3]{seven}
and the positive filter of \cite[\S\S2--4]{eight}. Their global count
has order \(T\log T\). The reciprocal-frequency bound for finite integer
spectra in \cite[Theorem~1]{ko} can cost order \(\sqrt J\) over all
octaves through \(2^J\) at the critical count.
The three same-author predecessors give candidate or provisional results.
Their methods are developed here with the estimates required for the critical count.
Popov and Chainikov study variation from Laplace continuation \cite{pc}, and
Popov and Solodov obtain lower bounds for both signs on short intervals
\cite{ps}. Our question fixes a global count and a controlled expansion and
asks which prescribed widths work for every member. The earlier Landau--Beurling
paper treats quiet windows for a broader meromorphic class \cite{landau}.
\section{A multiband polynomial with a sign margin}
\label{lower}
Given \(D>0\), take \(A=2(1+D)\), \(\kappa=128A\) and a large integer \(Q\).
Set \(h=A\sqrt{\log Q}\). For each \(\lceil\sqrt Q\rceil\le j\le Q\)
put \(X_j=2^j,\ m_j=\lceil \kappa X_j/\sqrt j\rceil,\ w_j=m_j/(64h)\).
Place \(m_j\) equally spaced nodes, endpoints included, in
\(I_j=[X_j,X_j+w_j]\). Write \(\Gamma\) for their union and \(Z=\sum m_j\).
Uniformly \(w_j/X_j=o(1)\), so \(I_j\subset[X_j,3X_j/2]\) eventually.

\paragraph{The cost of small values on many bands.}
For any probability $\mu$ on $[0,h]$, let $F(z)=\int\mathrm{e}^{izt}\,d\mu(t)$.
On the upper half-plane $|F|\le1$, and $F(i)\ge\mathrm{e}^{-h}$. Therefore
\begin{equation}\label{logbudget}
 \int_{\R}\frac{-\log|F(x)|}{\pi(1+x^2)}\,dx\le h .
\end{equation}
Indeed map the disk to the upper half-plane taking $0$ to $i$. The
submean inequality for $\log|F|$ bounds the means of $-\log|F|$ on
concentric circles by $-\log F(i)$. Fatou's lemma and the boundary
measure $dx/(\pi(1+x^2))$ give \eqref{logbudget}, including boundary zeros.

Suppose all node moduli are at most $\mathrm{e}^{-10Z}$. On $I_j$ write $m=m_j$,
$w=w_j$. The sum of absolute Lagrange basis values is bounded by
$(m-1)^{m-1}2^{m-1}/(m-1)!\le(2\mathrm{e})^{m-1}$: at node index $k$
the denominator has modulus $(w/(m-1))^{m-1}k!(m-1-k)!$, and every
numerator factor has modulus at most $w$. Since $|F^{(m)}(x)|\le h^m$,
real interpolation applied to the real and imaginary parts bounds the
error by $2(hw)^m/m!\le 2(\mathrm{e}/64)^m$. Since $Z\ge m$, this gives
$|F|\le (2\mathrm{e})^{m-1}\mathrm{e}^{-10Z}+2(\mathrm{e}/64)^m\le\mathrm{e}^{-m}$ for $m\ge2$.
The disjoint bands alone contribute to \eqref{logbudget} at least
\begin{equation}\label{loss}
 \sum_j\frac{m_jw_j}{16X_j^2}
  \ge \frac{\kappa^2}{1024 h}\sum_{j=\lceil\sqrt Q\rceil}^Q\frac1j>2h .
\end{equation}
Here \(\pi(1+x^2)\le16X_j^2\) on the band. Integral comparison gives
\(\sum1/j\ge\log((Q+1)/\lceil\sqrt Q\rceil)>(\log Q)/3\) eventually.
With \(\kappa=128A\) the displayed loss exceeds twice the budget in \eqref{logbudget}.
Keeping only the upper half of the octave indices would lose this logarithm.

\paragraph{Preserving the margin after normalization.}
Let $V(t)=(\cos\gamma t,\sin\gamma t)_{\gamma\in\Gamma}$.
Every point in the compact convex hull of $V([0,h])$ is a probability
average, with at least one coordinate pair of modulus exceeding
$\mathrm{e}^{-10Z}$. For the point $p$ nearest zero the projection inequality
gives $\langle p/\|p\|,V(t)\rangle\ge\|p\|$ throughout $[0,h]$.
The real coefficient vector has Euclidean norm one. Dividing by $\sqrt{2Z}$
gives a real polynomial $P$ supported on $\pm\Gamma$ with
\begin{equation}\label{margin}
 \sum_{\gamma\in\pm\Gamma} |\widehat P(\gamma)|\le1,\qquad
 P(t)\ge\mathrm{e}^{-10Z}/\sqrt{2Z}\ge\mathrm{e}^{-12Z}\quad(0\le t\le h).
\end{equation}
Passing a cosine-sine pair to its two complex coefficients costs their
Euclidean pair norm, at most their real $\ell^1$ norm. In particular
$|P|\le1$ on the whole real line.

\section{One series on infinitely many windows}\label{series}
At a proposed start \(U\) take \(Q=\lfloor(\log_2 U)/2\rfloor\).
Then \(h\ge D q(U)\) eventually, since \(\log Q/\log\log U\to1\).
Also \(Z=O_{\kappa}(2^Q)=O_{\kappa}(\sqrt U)=o(U)\).

Fix $\max(0,\theta)<\beta_0<\beta_1<\cdots\uparrow B$. Set $E_0=0$.
At stage $n$ fix $d_n=2^{-n}\exp[-B(E_{n-1}+1)]$. Choose the next start
$U_n$ along the prescribed sequence, beyond $E_{n-1}$ and sufficiently
large that the new dyadic range starts strictly above the
previous last index. With $Q_n,h_n,Z_n,P_n$ constructed at $U_n$, require
\[
 d_n\mathrm{e}^{-12Z_n}\mathrm{e}^{(\beta_n-\beta_{n-1})U_n}\ge3.
\]
The real-part increment and $d_n$ are fixed before this choice, while
$Z_n/U_n\to0$ along candidate starts. Put $E_n=U_n+h_n$ and define
\[
 g(u)=-\sum_{n\ge1}d_n\mathrm{e}^{\beta_nu}P_n(u-U_n).
\]
Translation changes only coefficient phases. Total coefficient mass is
at most $\sum d_n\le1$, so the series converges absolutely, locally
uniformly in $u$, with zero remainder. On $[U_n,E_n]$ earlier terms (an empty sum for $n=1$)
have combined modulus at most $\mathrm{e}^{\beta_{n-1}u}$; the current term is at
most $-3\mathrm{e}^{\beta_{n-1}u}$. For $k>n$ we have $u\le E_{k-1}$,
so the $k$th future term has modulus at most $2^{-k}$. Their sum cannot
change the sign, even at the endpoints.

\paragraph{Counting on the assembled spectrum.}
Each octave is used at most once. With \(k=\lfloor\log_2 T\rfloor\),
even counting the last octave in full costs at most
\(\sum_{1\le j\le k}\lceil \kappa2^j/\sqrt j\rceil=O_{\kappa}(2^k/\sqrt k)\).
For \(j\le k/2\) use a geometric sum of order \(2^{k/2}\); above
\(k/2\) use \(1/\sqrt j\le\sqrt{2/k}\). Thus the same expansion
satisfies the critical count. Dropping nodes with zero coefficients only reduces the counts.
Each block retains some coefficient by \eqref{margin}; distinct $\beta_n$ prevent cancellation between blocks. Thus the actual simple poles approach
$B$ without attaining it. 

\section{A finite positive filter}
In this section \(s=iz\) recovers the Fourier convention of Section~\ref{lower}. Use the bilateral transform \(\int e^{su}\,d\mu(u)\). The span of a measure is the
length of the smallest closed interval carrying it.
\begin{theorem}[Finite filter]\label{finite}
Fix \(K,C_0>0\), put \(J=\lceil\log_2(2+T)\rceil\), \(L=\sqrt{\log J}\) and
\(X_0=2^{\lceil10\log_2 J\rceil}\). Take a finite conjugate-symmetric multiset
with \(|\Re s|\le K\), \(X_0\le|\Im s|\le T\) and at most \(C_0 X/\sqrt{\log_2 X}\) upper nodes
in each dyadic octave \([X,2X)\). Count all nodes with multiplicity. There exists \(J_0(K,C_0)\) such that for every \(J\ge J_0\) and every such list a probability measure
of span \(O_{C_0,K}(L)\) annihilates the list with its multiplicities. One may choose a continuous density positive in the interior of its support. A separate probability with the same annihilation and span bound may be chosen
on every sufficiently fine uniform time grid, with mesh threshold depending on the list.
\end{theorem}

The cutoff is asymptotic: \(T\le 2^J-2\) while \(X_0\) is the smallest power of two
at least \(J^{10}\). For \(2\le J\le60\), \(X_0>T\); the first potentially occupied
case is \(J=61,\ X_0=2^{60}\). This feasibility threshold does not give the onset
of the estimates below. For the empty list use a triangular density, or a point mass for the grid assertion. Separate the remaining octaves by parity of \(\log_2 X\).
Within one color the enlarged intervals \([0.8X,2.2X]\) are disjoint. We construct one
filter per nonempty color and convolve them. In the proof \(b\) denotes a real observation
tilt and \(b_i+i\gamma_i\) an upper target. The uniform probability on \([-v,v]\) has
transform \(U_v(s)=\sinh(vs)/(vs)\), continued at zero. Start from \(U_L\), whose nonzero
zeros form the grid \(ikh\), \(h=\pi/L\). This is a frequency grid.

\subsection{Continuous redistribution}
For a band with \(n\) upper targets set \(a=\max(1+K,A n/L)\), \(r=X/8\), with \(A\) a
sufficiently large absolute constant. Uniformly \(a=o(X)\) as \(J\to\infty\). At each
\(\gamma_i\) start with the translated Cauchy probability \(p_a(v)=a/(\pi(a^2+v^2))\).
Its logarithmic potential satisfies
\begin{equation}\label{cauchy}
 \int p_a(v)\log|b+i(t-\gamma_i-v)|\,dv
 =\tfrac12\log\big((|b|+a)^2+(t-\gamma_i)^2\big)
 \ge\log|b+it-b_i-i\gamma_i|.
\end{equation}
The inequality uses \(|b-b_i|\le |b|+a\). For \(b>0\), differentiation in \(b\) reduces the identity to convolution of two Poisson
kernels (their Fourier multipliers are \(e^{-a|\xi|}\) and \(e^{-b|\xi|}\)).
After subtracting \(\log b\) the constant is fixed at infinity. Evenness and local
integrability of the logarithm give the other tilts.

Truncate \(p_a\) at \(|v|=r\) and replace the omitted mass by uniform density on
\(r/2\le|v|\le r\). The resulting even probability \(p\) is bounded by \(c/a\) and
\(\int v^2p(v)\,dv\le c ar\), since the omitted mass is \(O(a/r)\). The excess of
the atom's potential over that of the translated \(p\) is at most \(c a/r\) everywhere.
Indeed the change on the right side of this upper estimate is the tail potential minus
the wing potential. In units of \(r\) their masses agree, so the factors \(\log r\)
cancel. After division by \(a/r\), the tail density is bounded by \(c/v^2\) outside
\([-1,1]\), and the wing density is bounded on a compact set. Subtract
\(\log(1+|z|)\) inside both potentials. The positive contribution of the tail is bounded
by its \(\log(1+|v|)\) moment. For the wing, the negative contribution is bounded by
integrability of the logarithm for bounded \(z\), and by the distance comparison for
\(|z|\ge 2\). This gives the claimed sign and uniformity for complex \(z\).

\subsection{Rounding to zeros}
Take the interval \(I\) with half-grid endpoints immediately outside
\([7X/8,17X/8]\). Its constant background density \(1/h\) has mass equal to the number
of grid points inside it. From that density subtract \(\sum_i p(v-\gamma_i)\).
The omitted mass is at most \(2a/(\pi r)\), so
\(n\|p\|_\infty\le (Ah)^{-1}(1+2(a/r)^2)\).
Fix \(A\ge 6\), then increase \(J\): \(a/r\le8(1+K)/X+8AC_0/(L\sqrt{\log_2 X_0})\)
is eventually at most one. The residual density lies between \(1/(2h)\) and \(1/h\).
Its mass \(m\) is an integer. Put an auxiliary frequency at each quantile of mass
\(k+1/2\), \(0\le k<m\). Replace the grid zeros over \(I\) by the \(n\) target zeros
and these \(m\) imaginary-axis zeros, and make the conjugate replacements below the axis.
Let \(R_X(s)\) be the monic ratio of the products of new linear factors to old ones.
The counts agree, \(R_X(b)>0\) on the real line, and \(U_L\prod_X R_X\) is entire:
one old simple grid zero pays each denominator before the new multiplicities are counted.

\begin{lemma}[Rounded potential and derivatives]\label{round}
The slack \(J^4\) dominates rounding variation and gives exponential tail suppression while costing only \(O(J^4/X_0)\) in span. Put \(E_X=J^4+n a/X\) and \(\lambda_X=X+|b|\). If \(D_X(s)\) is the distance to the
old zeros in the two intervals, then
\begin{equation}\label{globalR}
 \log|R_X(s)|\le c E_X+\log_+(h/D_X(s)).
\end{equation}
For some fixed \(\eta>0\), there is a branch \(d_X=\log R_X\), real at \(b\), on
\(|s-b|\le\eta\lambda_X\), with
\begin{equation}\label{localR}
 |d_X(b)|\le c E_X,\qquad |d_X''(s)|\le c E_X/\lambda_X^2 .
\end{equation}
Constants are uniform in the spacings and in \(b\).
\end{lemma}
\begin{proof}
For one upper band let \(T,P,Q,A_0,G,H_0\) denote respectively the
target atoms, their translated truncated Cauchy densities, the residual density,
its auxiliary atoms, the old grid atoms, and the background density.
Thus \(P+Q=H_0\). Writing \(\mathcal L_s(\nu)=\int\log|s-z|\,d\nu(z)\),
the upper-band log ratio is the sum
\[
 \mathcal L_s(T-P)+\mathcal L_s(A_0-Q)+\mathcal L_s(H_0-G).
\]
Reflection gives the other band. The first term needs an upper comparison,
the second an upper estimate on auxiliary atoms, and the third a lower estimate
on the grid potential. For a clipped kernel \(k\) and a discrepancy function
\(D\) vanishing at both endpoints, \(\int k\,dD=-\int D\,dk\);
its absolute value is at most \(\|D\|_\infty\operatorname{Var}(k)\).
For \eqref{globalR}, the continuous comparison costs \(O(na/X)\) by \eqref{cauchy}
and truncation. Each quantile count differs from its residual cumulative mass by at
most one, and the endpoint discrepancy vanishes. The same statements hold for the old
grid and its background. Clip the log-distance kernel below at \(\log h\). Along \(I\)
it first decreases and then increases, with total variation
\(O(1+\log(2+X/h))\): distance is Lipschitz and the clipped minimum is at least \(h\)
before taking logs. More precisely, if \(D_{\min},D_{\max}\) are the extreme distances,
the variation is bounded by \(2\log[(h\vee D_{\max})/(h\vee D_{\min})]
\le 2\log(1+|I|/h)\). Here \(\vee\) denotes the maximum. Integration by parts gives this error for each count. Clipping
changes either density integral by \(O(h^{-1}\int_{-h}^h\log(h/|v|)\,dv)=O(1)\).
For the numerator atoms clipping is an upper bound. Restoring the denominator can
cost \(\log_+(h/D_X(s))\) at the nearest point. Any second point within \(h\) is at
distance at least \(h/2\). The reflected interval has the same estimates and at most
one grid point in total is within \(h/3\). The variation costs are absorbed by \(J^4\).

For \eqref{localR} take \(\eta\) sufficiently small. Throughout the disk all segments
from \(i\gamma_i\) to its removal and to its target are at distance \(\gg\lambda_X\);
the same holds after reflection. Indeed for any point \(z\) on those segments
\[
 |s-z|\ge \max(|b|-K,7X/8-h)-\eta(X+|b|)\gg X+|b|
\]
once \(X_0\ge 10(K+1)\) and \(\eta\) is sufficiently small and absolute. For the log kernel and its derivative of order \(k=2\),
the displacement by \(b_i\) costs \(O_k(K/\lambda_X^{k+1})\), also with \(k=0\).
The difference for the removal relative to its center costs
\(O_k(aX/\lambda_X^{k+2})\) by Taylor's formula, evenness and the second moment.
Quantizing either density costs \(O_k(X/\lambda_X^{k+1})\) by discrepancy applied to
the differentiated kernel. Summing the first two errors over \(n\) nodes proves the
estimates since \(a\ge K\) and \(X\le\lambda_X\). At order zero only real log values
are needed at \(b\); at order two the comparison bounds the complex derivative.
\end{proof}
\section{Positivity by tilted inversion}
For the current color let \(\mathcal X\) consist of its occupied octaves together with
\(X_0\), counted once. If \(X_0\) is an extra block, set \(R_{X_0}=1\), \(E_{X_0}=J^4\).
Put \(m_X=\lceil M E_X\rceil\), with \(M\) a fixed constant to be chosen, and set
\[
 F_0(s)=U_L(s)\prod_{X\in\mathcal X}U_{1/X}(s)^{m_X},\qquad
 R(s)=\prod_{X\in\mathcal X}R_X(s),\qquad F(s)=F_0(s)R(s).
\]
The support budget is
\begin{equation}\label{budget}
 S=L+\sum_X m_X/X\ll_{C_0,K,M} L+(1+J^4)/X_0+(\log J)/L\ll L .
\end{equation}
Indeed \(na/X^2\ll_K n/X^2+n^2/(LX^2)\). The first term is
geometrically summable; the second contributes at most
\(C_0^2 L^{-1}\sum_{j\le J}1/j\). Ceilings and the dummy block are
covered by \((1+J^4)\sum_{X\ge X_0}X^{-1}\ll(1+J^4)/X_0\),
where the sum runs over dyadic \(X\).

Initially \(F\) gives a \emph{signed} continuous density \(f\) on \([-S,S]\).
Indeed after pole removal it is entire, and outside a list-dependent disk \(R\) is
bounded. The uniform factors give a bound \(C(1+|s|)^{-3}\exp(S|\Re s|)\) there.
Vertical contour translation in Fourier inversion gives the stated support and identifies
the inverse of \(F(b+it)\) with \(e^{bu}f(u)\). Conjugation makes \(f\) real.
All positivity estimates below are uniform even though this support-only argument may
use list-dependent constants.

\subsection{Uniform estimates in the tilt}
For each real \(b\) define
\[
 \lambda_0=X_0+|b|,\quad l=(L^{-1}+|b|)^{-1},\quad V=\sum_X m_X/\lambda_X^2,
 \quad r_b=(\log R)'(b).
\]
Let \(\Phi(t)=F_0(b+it)/F_0(b)\) and \(\Psi(t)=F(b+it)/F(b)\); both denominators
are positive. A uniform law of half-width \(v\) tilted by \(e^{bu}\) has variance at
most \(c/\lambda^2\), \(\lambda=v^{-1}+|b|\), and normalized transform bounded by
\[
 \min(1,c\lambda/|t|),\qquad
 \exp\{-c_1\min(1,t^2/\lambda^2)\}.
\]
Write \(\kappa=v|b|\) and \(Y=\lambda\) times the distance from the
favored endpoint. For \(\kappa>0\), \(Y\) has density proportional to
\(\exp[-\kappa y/(1+\kappa)]\) on \([0,2(1+\kappa)]\).
At zero the limit is uniform on \([0,2]\); at infinity it is exponential
of mean one. On compact parameter intervals the first three moments vary
continuously, and for \(\kappa\ge1\) the unnormalized densities are
bounded by \(e^{-y/2}\). Thus the variance is uniformly bounded above
and away from zero, and the absolute third moment is uniformly bounded.
For a centered characteristic function the squared modulus is
\(1-\operatorname{Var}(Y)\xi^2+O(|\xi|^3)\) at scaled frequency
\(\xi=t/\lambda\), with uniform error. Taylor expansion of the squared modulus at zero gives quadratic contraction. Each law,
including the limit, has modulus strictly below one at nonzero frequencies, giving
uniform contraction on compact annuli in \(t/\lambda\). The explicit sinh formula
gives \(c\lambda/|t|\) for the tail (use \(|b|\coth(v|b|)\ll\lambda\) by continuity
also at zero). In particular \(U_L\) contributes a factor at most \(c/(1+l|t|)\).

\begin{lemma}[Tilted comparison]\label{comparison}
There is a fixed sufficiently large \(M\) such that, uniformly in real \(b\),
the inverse-transform error between \(\Psi\) and \(e^{itr_b}\Phi\) in supremum norm is at most
\[
 \frac{c/M+o_{J\to\infty}(1)}{l+\sqrt V}.
\]
Here \(c\) is independent of \(M\); the onset may depend on \(M,C_0,K\).
\end{lemma}
\begin{proof}
On \(|t|\le\eta\lambda_0\), subtract \(itr_b\) from
\(\sum_X(d_X(b+it)-d_X(b))\). The complex remainder has modulus at most
\((c/M)Vt^2\) by \eqref{localR}. The uniform factors in \(\Phi\) contract by
\(\exp(-c_2 Vt^2)\) in this range. Using \(|e^z-1|\le |z|e^{|z|}\) gives
\[
 |\Psi(t)-e^{itr_b}\Phi(t)|
 \le \frac{c}{M}\frac{Vt^2 e^{-c_2Vt^2/2}}{1+l|t|}.
\]
Its integral is \(O(1/[M(l+\sqrt V)])\): using respectively \(1+l|t|\ge 1\) and \(1+l|t|\ge l|t|\), then scaling by \(\sqrt V\), gives bounds
\(O(1/\sqrt V)\) and \(O(1/l)\) for the integral without \(1/M\).

Outside this central range, compare each octave scale with the observation frequency.
If \(|t|\le\eta\lambda_X\), the real log cost for \(R_X(b+it)/R_X(b)\) is at
most \(cE_Xt^2/\lambda_X^2\), since its linear term is imaginary. Otherwise
\eqref{globalR} and \eqref{localR} give cost \(cE_X\) apart from the nearest pole.
In particular \(-d_X(b)\le cE_X\) bounds the denominator cost. This cost is at most \(c_\eta E_X\min(1,t^2/\lambda_X^2)\).
If \(s=b+it\) is within \(h/3\) of a removed grid point \(ikh\), then
\[
 |U_L(s)|/U_L(b)\le c\,|s-ikh|/h .
\]
Indeed \(\sinh(Ls)=(-1)^k\sinh(L(s-ikh))\), \(|s|\ge 2h/3\) and \(U_L(b)\ge1\).
This pays the only unbounded pole loss; take the removable limit at equality.
The bounded losses at other blocks fit in \(E_X\).

Once the pole has been paid for we use no tail decay from \(U_L\). Reserve four \(X_0\) smoothing factors for an integrable tail and take \(M\)
large enough that the other contractions dominate all block costs. For both
\(|\Psi|\) and \(|\Phi|\) the resulting bound is
\[
 c(1+|t|/\lambda_0)^{-2}
 \exp\!\left(-c_3\sum_X m_X\min(1,t^2/\lambda_X^2)\right).
\]
The four reserved factors give power \(-4\), of which \(-2\) suffices. On \(|t|>\eta\lambda_0\) its integral is \(O(\lambda_0 e^{-c_\eta m_{X_0}})\).
This is \(o(1/(l+\sqrt V))\) \emph{uniformly}:
\(\lambda_0 l\le1+X_0 L\) and \(\lambda_0\sqrt V\le\sqrt{\sum_Xm_X}\le e^{O_{C_0,K,M}(J)}\),
whereas \(m_{X_0}\ge M J^4\). Sum the two integrals and apply Fourier inversion
with factor \(1/(2\pi)\).
\end{proof}

\subsection{Why the comparison reaches the edges}
The tilted baseline law has mean \(\mu_b=(\log F_0)'(b)\) and variance at most
\(c(l^2+V)\). Its density \(p_b\) is log-concave: the tilt factors through the convolution
and adds a linear term to each log density. Convolution preserves log-concavity by the marginal and convolution theorems \cite[Theorems~6--7]{prekopa}.
At the mean, Jensen's inequality and the entropy bound obtained by comparison to the
Gaussian with the same mean and variance give
\[
 \log p_b(\mu_b)\ge\int p_b\log p_b
 \ge -\tfrac12\log(2\pi e\,\Var(p_b)).
\]
Thus the reference density is at least \(c_4/(l+\sqrt V)\) precisely where it is needed.
With the positive exponential convention, the inverse of \(e^{itr_b}\Phi(t)\) is \(p_b(u-r_b)\); at \(u=\mu_b+r_b\) its argument is the baseline mean.
The constants are chosen in the following order. Fix the absolute \(A,\eta\) in the
rounding argument. Fix an absolute \(M\) so the near-zone Taylor cost uses at most half
the Gaussian decay, the far-zone contractions absorb the block costs, and \(c/M<c_4/2\).
Only then increase \(J\) depending on \(K,C_0,M\), so the truncation and strip estimates
hold and the uniform tail error is below \(c_4/4\) in units of \(1/(l+\sqrt V)\).
Thus the support constant in \eqref{budget} depends only on \(K,C_0\). The inverse of \(\Psi\), namely \(e^{bu}f(u)/F(b)\), is strictly
positive there for \emph{every} real \(b\).

The map \(b\mapsto\mu_b+r_b\) is continuous. Each tilted uniform mean tends to its
favored endpoint at infinite tilt, and \(R'/R\to0\) on the real axis since \(R\) is
a finite monic rational product of equal degrees. Hence the two limits of the map
are \(-S\) and \(S\). The intermediate value theorem reaches every point of the open
support interval without assuming monotonicity of the map. Continuity gives nonnegativity
at its endpoints. Normalize by \(F(0)\), translate to a forward interval, and convolve
the color filters.

The optional grid form provides a polynomial filter with nonnegative coefficients. For the grid assertion, form the real moment vector of all target exponentials on
this interval, adding their time-weighted powers for prescribed derivatives.
Zero lies in the relative interior to the convex hull of this curve in its linear span. Otherwise a
nonzero supporting linear functional there gives a nonnegative real analytic function
of zero average against the constructed probability. It vanishes on an open interval
of positive density and hence identically, a contradiction. By uniform continuity
the support functions of sufficiently fine grid hulls differ uniformly from the
continuous one by less than its interior-ball radius. Also take \(\delta<\pi/T\) so distinct targets have distinct exponential images. The hulls contain zero and give
nonnegative weights \(q_k\) on grid points \(k\delta\) in the forward support interval.
Write \(P(z)=\sum_k q_k z^k\). At \(z=e^{\delta s_i}\ne0\), the derivative moments give
\(\delta^j(z\partial_z)^jP(z)=0\) for \(0\le j<m_i\), where \(m_i\) is the prescribed multiplicity.
The coefficient of \(P^{(j)}(z)\) in the Euler derivative is \(z^j\), so induction gives \(P^{(j)}(z)=0\) throughout this range. The grid choice bounds \(\delta\deg P\) by the span.
This completes the proof of Theorem~\ref{finite}.

\section{Detection on every late interval}
We give the transfer to \eqref{result} to track the surviving amplitude and window
origin; the selection and tail argument follow \cite[\S5]{six}. Choose
\(\theta<\sigma<B\). Select a real exponent above \(\sigma\) of largest real part if one exists.
Otherwise select \(\rho_*=\beta_*+i\omega\) of least positive ordinate among upper
exponents (taking the largest real part in a tie) above \(\sigma\). In either case write \(\beta_*=\Re\rho_*\).
We average the expansion normalized by \(e^{-\beta_*u}\).

Take \(T=U+|\omega|\) (set \(\omega=0\) for real selection), and use the cutoff \(X_0\)
of Theorem~\ref{finite} for that \(T\). For unwanted upper pairs above \(\sigma\) with
\(2X_0+2|\omega|\le\gamma\le U\), impose the three nodes
\((\beta-\beta_*)+i(\gamma+j\omega)\), \(j=0,\pm1\), and their conjugates.
Both real parts lie in \((\sigma,B]\), so take \(K=B-\sigma\), and the global count bounds the augmented octave count by
\(O_g(X/\sqrt{\log_2 X})\). Indeed the preimages of an augmented octave lie below \(3X\) for large \(U\), and each original upper node contributes at most three times. Translate the filter forward. At a nonreal selection reweight it by
\(1+\cos(\omega v-\phi)\); the three zeros preserve each unwanted cancellation.
With \(D(t)=\int e^{itv}\,d\mu(v)\), the unnormalized selected multiplier is
\(D(\omega)+e^{-i\phi}D(2\omega)/2+e^{i\phi}/2\). Its squared modulus averaged
over four quarter-turn phases is at least \(1/4\). Choose a phase with numerator of modulus at least \(1/2\). If its mass were zero, the nonnegative weight would vanish \(\mu\)-almost everywhere and the numerator would be zero. The mass is at most two, so normalization retains modulus at least \(1/4\).
A real selection already has multiplier one; the three equal shifted nodes then impose redundant multiplicities within the count budget.

Remove each remaining unwanted low upper pair with masses proportional to
\(1,\exp(-(\beta-\beta_*)\pi/\gamma)\) at \(0,\pi/\gamma\).
Their convolution costs \(O_g(1+\sum_{1\le j\le\log_2(4X_0)} j^{-1/2})=O_g(\sqrt{\log J})\) by dyadic summation.
For large \(\gamma\) its individual normalized selected modulus is at least
\(\cos(\pi\omega/(2\gamma))\) by projection onto the half-angle.
For \(\gamma\ge 2\omega>0\), minus the logarithm of this cosine is
\(O_\omega(\gamma^{-2})\). Dyadic summation gives \(\sum_{\gamma\ge 2\omega,\ \gamma>0}
\gamma^{-2}<\infty\), so every partial product over these pairs has the same positive
lower bound. At a tie \(\gamma=\omega>0\) the unequal real parts give unequal weights, so their difference at the selected ordinate is nonzero. The finitely many remaining nonzero factors cost only a fixed constant. A finite low factor can kill the
selection only for equal weights and opposite phases. Minimality gives
\(\gamma\ge\omega\), so this would duplicate the selected exponent. In the real
case keep all real terms above \(\sigma\), which have positive coefficients.

Lastly convolve \(\lceil(B-\beta_*+\epsilon)U/\log 2\rceil\) uniforms on
\([0,8/U]\) for fixed \(\epsilon>0\). Each normalized-exponent multiplier at height
\(\gamma>U\) is at most \((1+e^{8(B-\beta_*)/U})/8<1/2\) eventually by integration.
At the selected mode each has modulus \(1-O_\omega(U^{-2})\). Total extra span is
bounded and the final probability density is bounded by \(U/8\).
The full forward span is \(W=O_{g,\theta}(q(U))\).
On each finite averaging interval the exponential series converges absolutely and uniformly by \(\sum|a_\rho|<\infty\) and the common real-part bound. Termwise averaging is thus valid. At an origin \(t=U+O_g(1)\) the earlier filters cost the high tail at most
\(e^{(B-\beta_*)W}\); after the last convolution its contribution is
\(O_g(e^{-\epsilon U+O_g(W+1)})\). Lower real parts and the remainder tend to
zero after normalization since \(\sigma<\beta_*\). For each given \(U\), translate
the origin forward by at most one selected period to align the surviving cosine;
the real case needs no translation. The positive part of the normalized expansion
therefore has average bounded below by a fixed \(c>0\). The translated probability \(\nu\) is supported in the claimed forward window and has density at most \(U/8\). Since \(u\ge U\) there,
\[
 c\le\int e^{-\beta_*u}\max(g(u),0)\,d\nu(u)
 \le \frac{U}{8}e^{-(\beta_*-\theta)U} I_\theta(U,Cq(U)).
\]
This proves \eqref{result} for any fixed \(0<d<\beta_*-\theta\).

If \(H(U)/q(U)\to\infty\), monotonicity of the integral gives the
prescribed-width assertion. Otherwise choose a bounded-ratio subsequence and fix a
constant above its ratios. The single series constructed in Section~\ref{series}
for that constant and sequence has the same global count and is strictly negative
on a subsequence of the closed windows. This proves necessity and Theorem~\ref{main}.

\section*{Assurance and attribution}
The Lean formalization covers both theorems in full. For Theorem~1 it proves the single-series obstruction, the detection bound and the prescribed-width equivalence. For Theorem~2 it proves the finite-filter conclusion, including the fine-grid assertion. The independent source rebuild checked all four unconditional exports. Both theorems have candidate status under the author's AI Assisted Mathematical
Research Public Release Standard (AIM-R v2.6, editorial edition 2
\cite{aimr}). GPT and Codex contributed to the proofs and their formal verification. Claude suggested
the original Landau investigation. Claude Opus 5.5 reviewed private Revision 1. The exposition follows the readability
companion \cite{read}. The support archive includes the editable sources and the verification report at \texttt{verification/report.pdf}.

\end{document}